\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.08in,top=1in,bottom=1in,headsep=.19in]{geometry}
\usepackage{amsmath,amssymb,amsthm,libertine}
\usepackage[libertine]{newtxmath}
\usepackage{microtype,booktabs,xcolor}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdfauthor={Josh Winters},
 pdftitle={Tight tripod decompositions near uniform mass on six sites},
 pdfsubject={Finite Ptolemy spaces and the maximum of a distance quadratic form},
 pdfkeywords={Ptolemy inequality, cut cone, tripod, pentagonal inequality}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\tr}{\mathsf T}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\cone}{\operatorname{cone}}

\ifdefined\pdfglyphtounicode
  \newcommand{\mapdelimiter}[2]{%
    \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
    \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
  \mapdelimiter{parenleft}{0028}\mapdelimiter{parenright}{0029}
  \mapdelimiter{bracketleft}{005B}\mapdelimiter{bracketright}{005D}
  \mapdelimiter{braceleft}{007B}\mapdelimiter{braceright}{007D}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationtext.1}{2211}
\fi
\allowdisplaybreaks[1]
\begin{document}
\title[Tight tripod decompositions on six sites]{Tight tripod decompositions near\\ uniform mass on six sites}
\author{Josh Winters}
\address{FriendMachine}
\date{30 December 2026}

\begin{abstract}
Let $D$ be a symmetric nonnegative matrix of order six with zero
diagonal satisfying the Ptolemy inequalities. Suppose that $Dp$ is
constant for a probability vector $p$ sufficiently close to uniform.
We express $D$ as a sum of pseudometrics with at most three distinct
points. The same law $p$ maximizes the mean distance of every
summand. This extends the uniform case of Wang, Cao, Li and Gao.
The neighborhood has an unspecified absolute radius, independent
of the distances even when labels coincide. For diameter one and minimum off-diagonal entry $m>0$,
we also give the explicit sufficient bound
$\|p-\mathbf1/6\|_1\le 10^{-5}m^2$.
The proof identifies the facets of the cone of tight tripods at
uniform mass using permutation matrices and gives a quantitative
pentagonal inequality. To handle collisions we separate
the mixed differences of pairs from their individual row differences
and give a direct construction for two clusters of three sites.
\end{abstract}
\maketitle

\section{Common maximizers}
On a finite label set $V$, let a \emph{table} be a symmetric
nonnegative real matrix $D$ with zero diagonal. Write $\Delta_V$
for the probability simplex and put
\[
 Z(D)=\max_{q\in\Delta_V}2q^\tr Dq.
\]
The objective is twice the expected distance of two independent
draws. A \emph{tripod} is a pseudometric with at most three points
after identification of coincident labels. It is \emph{tight at $p$}
if $2p^\tr Dp=Z(D)$ for its distance table $D$.
We ask when a table can be written as a finite sum of tripods
tight at the same probability vector.

Zhou~\cite[Problem~8.2]{Zhou} asks whether three-block partitions
determine the asymptotic rank exponent of every nonnegatively
weighted graph tensor over every field. In the geometric
comparison of Wang, Cao, Li and
Gao~\cite{Wang}, one seeks to dominate a table with $Z(D)\le1$ by
a convex combination of tripods with the same bound. Equivalently,
one considers the cost
\[
 H(D)=\inf\left\{\sum_{\nu}Z(T_\nu)\ \middle|\
          T_\nu\text{ tripods},\quad \sum_{\nu}T_\nu\ge D\right\},
\]
where sums are finite and order is entrywise. Indeed a cover of
cost at most one gives a mixture by normalizing each nonzero tripod
and assigning any unused weight to zero. The feasible normalized
tripods form a compact set, since $Z$ bounds each entry by testing
equal masses on its endpoints. Their convex hull is compact
by Carath\'eodory's theorem (sixteen terms suffice on six labels).
For $D\ne0$ take a limit of covers normalized by their costs to
attain the infimum.

Always $Z(D)\le H(D)$ by testing one law in every summand.
An exact sum of tripods tight at $p$ gives
\begin{equation}\label{eq:HZ}
 H(D)=Z(D)=2p^\tr Dp .
\end{equation}
Conversely, if $Z(D)=H(D)$ and a maximizing law $p$ has full support,
every optimal cover is such a sum. In fact equality must hold at both
steps of
\[
 2p^\tr Dp\le\sum_\nu 2p^\tr T_\nu p\le \sum_\nu Z(T_\nu),
\]
and every entry has positive weight in the first comparison.

We call $D$ \emph{Ptolemaic} if
\begin{equation}\label{eq:pt}
 D_{ij}D_{kl}\le D_{ik}D_{jl}+D_{il}D_{jk}
 \qquad (i,j,k,l\in V).
\end{equation}
Repeated labels give automatic inequalities. The 45 comparisons on
six labels impose no triangle hypothesis in our statements.
Write $u=\one/6$ on six labels. Our main result is the following.

\begin{theorem}\label{thm:main}
There is an absolute $\rho>0$ with the following property.
Let $D$ be a Ptolemaic table on six labels and suppose
\[
             Dp=c\one,\qquad p\in\Delta_V,\qquad \|p-u\|_1<\rho .
\]
Then $D$ is a sum of tripods tight at $p$, and $H(D)=Z(D)=2c$.
We also have the following more specific conclusions.
\begin{enumerate}
\item If $p=u$, the summands may be taken to be multiples of
cuts into two triples and of tables equal to one between the
three pairs of a perfect matching and zero within each pair.
For common row sum $r$ the value is $r/3$.
\item If $\max D_{ij}=1$ and $m=\min_{i\ne j}D_{ij}>0$, it
suffices that $\|p-u\|_1\le 10^{-5}m^2$.
\end{enumerate}
\end{theorem}

In particular, it suffices that a maximizing law lie in the stated
neighborhood, taking $\rho<1/6$. Such a law has full support, so
variation along $e_i-e_j$ shows that all entries of $Dp$ agree.
The theorem also implies the three-block comparison for any
nonnegative edge weights $w$ in the form
\[
 \sum_{i<j}w_{ij}D_{ij}
 \le Z(D)\max_{\substack{T\ {\rm tripod}\\ Z(T)\le1}}
                      \sum_{i<j}w_{ij}T_{ij}.
\]
This follows by applying the maximum to each normalized summand.

Wang et al.~\cite[Theorems~8 and~41]{Wang} give the comparison for
normalized Ptolemaic pseudometrics on at most five sites and for
six sites with all row sums equal to three, respectively. They
assume the triangle inequalities, which follow here from
constant potential and Ptolemy by~\eqref{eq:tri}. The latter normalization
corresponds here to $p=u$ and $2c=1$. Their Section~9.2 also states a
neighborhood result for objectives whose support becomes bipartite
after deleting at most two edges. Our conclusion for sufficiently
nearby laws is an exact decomposition of the table itself.
It gives the comparison for all nonnegative objectives at once,
with no restriction on their support. The nonuniform six-site
example in their Section~9.2 shows that a comparison without
any restriction on the data can fail at the geometric level.
Our theorem concerns distance tables. Applying it to the full
tensor question would require controlling which tables and masses
occur for a given graph.

We give a proof at uniform mass that tracks the slack of every
defining inequality. This is needed because the collection of available tight tripods changes
as soon as the masses move. For example, a cut becomes unusable
by itself as soon as its sides have unequal mass.

The explicit estimate settles the case in which distances stay
bounded away from zero. The proof of an absolute radius must also
handle tables approaching the boundary. If the limit consists of two
triples, we couple cuts inside the two triples to match all mixed
differences between them. In every other degenerate limit, the
coincidence classes have size at most two. We remove the differences
between members of a pair by subtracting suitable tight tripods,
leaving a table on the classes. Neither argument compares the
rates at which different distances go to zero.

\section{Potential and coordinates}
Suppose $D\ne0$ is Ptolemaic, $p$ has full support and
$Dp=c\one$. Then $c>0$. Average~\eqref{eq:pt} over $l$ with weights $p_l$. The term with
$l=k$ contributes $2p_kD_{ik}D_{jk}$ to the slack, giving
\begin{equation}\label{eq:tri}
 c(D_{ik}+D_{jk}-D_{ij})\ge 2p_kD_{ik}D_{jk}.
\end{equation}
Thus $D$ is a pseudometric and every triangle on three distinct
points of its metric quotient is strict.

For a subset $S$ let $X_S$ be the cut table, one across the split
$S\mid V\setminus S$ and zero elsewhere. A tripod on three blocks
$B$ has the form $\sum_B a_B X_B$ with $a_B\ge0$. Indeed, the arm
at the first block is half the sum of the two incident distances
minus half the opposite distance. A two-block tripod is a multiple
of a cut. For $\one^\tr v=0$ we have
$v^\tr X_Sv=-2(\sum_{i\in S}v_i)^2$. Hence a tripod $T$ with
$Tp$ constant is tight at $p$, by expanding at $p$ in the direction
$q-p$. Write
\[
                 p(S)=\sum_{i\in S}p_i,\qquad z_S=1-2p(S).
\]
The potential on block $B$ of a tripod with arms $a_C$ equals
$\sum_C p(C)a_C+z_B a_B$. Thus we may use arms proportional to
$1/z_B$ whenever all three block masses are less than $1/2$.
A cut is tight precisely when both sides have mass $1/2$.

We will also use the vector space of real symmetric hollow matrices
$M$ satisfying $Mp=c\one$ with $c$ free. For a fixed label $h$ with
$0<p_h<1/2$ the entries away from $h$ are unrestricted linear
coordinates. In fact
\begin{equation}\label{eq:coords}
 (1-2p_h)c=\sum_{i,j\ne h}p_i p_jM_{ij},\qquad
 M_{ih}=\frac{c-\sum_{j\ne h}p_jM_{ij}}{p_h}\quad(i\ne h).
\end{equation}
The first identity follows by deleting the row and column of $h$
from the weighted double sum. Conversely it ensures the equation
in row $h$ after the other rows have been filled in. At uniform
mass on six labels the common row sum $r$ is half the sum of the
ten coordinates, and $M_{ih}=r-\sum_{j\ne h}M_{ij}$.

\section{The cone at uniform mass}
Let $\mathcal G$ consist of the ten cuts into two triples and the
fifteen matching tables in Theorem~\ref{thm:main}. They are tight
at $u$, the matching tables having three arms equal to $1/2$.
For an integral vector $b$ of sum one write
\[
                    F_b(M)=-\sum_{i<j} b_i b_j M_{ij}.
\]
These are the usual hypermetric slacks of cut geometry~\cite{Deza}.
On $X_S$ the slack is $b(S)(b(S)-1)\ge0$, where $b(S)=\sum_{i\in S}b_i$.

\begin{lemma}\label{lem:facets}
In the space of real symmetric hollow six-site matrices with equal
row sums, $\cone(\mathcal G)$ is defined by $F_b\ge0$ for the
permutations of
\[
             (1,1,-1,0,0,0),\qquad (1,1,1,-1,-1,0).
\]
The 60 triangle and 60 pentagonal inequalities are its facets.
\end{lemma}

\begin{proof}
We give a permutation matrix proof of the facet description used
in the proof of Wang et al.~\cite[Theorem~41]{Wang}. Write
$\mathcal C$ for the ten unordered cuts into triples, using
$X_C$ for the table of $C\in\mathcal C$. These tables form a basis.
Indeed the space has dimension ten by~\eqref{eq:coords}, and their
Gram matrix in the fifteen unordered entries is $4I+5\one\one^\tr$.
Each cut separates nine pairs, and any two distinct cuts separate
five pairs in common.

For a perfect matching $M$ let $H_M\subset\mathcal C$ consist of
the four cuts separating the endpoints of every edge of $M$.
Its matching table is
\[
 T_M=\frac13\sum_{C\in\mathcal C}X_C-\frac12\sum_{C\in H_M}X_C .
\]
In fact six cuts separate any given pair. Among the four cuts in
$H_M$ all four separate a matched pair and two separate any other
pair. Thus a nonzero functional in the dual cone, normalized so
its values $y_C$ on the basis sum to one, corresponds to a point of
\[
 \mathcal P=\left\{y\ge0:\ \sum_C y_C=1,\quad
        y(H_M)\le\tfrac23\ \text{for every }M\right\},
 \qquad y(H)=\sum_{C\in H}y_C .
\]
The vertices of $\mathcal P$ give precisely the facets of the
original full-dimensional cone.

\smallskip
\noindent\emph{A large coordinate at every vertex.}
For distinct matchings $M,N$, their union consists of a common
edge and a four-cycle if they share an edge, and a six-cycle
otherwise. Counting bipartitions of these components gives
$|H_M\cap H_N|=2$ in the first case and $1$ in the second.
If both inequalities are tight, the intersection has mass at
least $1/3$.

Suppose a vertex has all coordinates below $1/3$. Its support
has size $k\ge4$, so at least $k-1$ matching inequalities are
tight. Their matchings pairwise share an edge. Any third matching
sharing an edge with each of two such matchings must contain
their common edge, since on the remaining four labels each edge
of one meets every edge of the other. Exactly three matchings
contain a given edge. Hence $k=4$ and all three are tight.
Each cut separating that edge belongs to exactly two of the
three sets, by the two ways to match the remaining labels across
the cut. The three tight equalities sum to two, so these cuts
carry all the mass. Each of the three disjoint pairwise
intersections must then have mass $1/3$, requiring at least six
positive coordinates. This contradicts $k=4$.

\smallskip
\noindent\emph{The region $y_C\ge1/3$ for a fixed cut $C$.}
A vertex of $\mathcal P$ in this region remains a vertex after
restriction to the region. Write $m=y_C$. Only the six matchings with $C\in H_M$ need to
be tested, since the other coordinates sum to at most $2/3$.
Number each side of $C$ from one to three. These matchings are
the six permutations between the two sides. Each other cut
arises uniquely by swapping a pair of labels across $C$.
It belongs to $H_M$ for exactly the two permutations matching
that pair, one even and one odd. Conversely an even and an odd
permutation agree on exactly one pair, since their relative
permutation is a transposition.

Arrange the nine other coordinates as a $3\times3$ matrix $A$
indexed by the even and odd permutations. The six inequalities
say that every row and column sum is at most $d=2/3-m$.
Append a column of row deficits and a row of column deficits,
putting $m-1/3$ in the bottom right corner. The resulting matrix
$B$ has all row and column sums equal to $d$, since the entries
of $A$ sum to $1-m$. This gives an affine bijection onto the slice
\[
 B\ge0,\qquad B\one=B^\tr\one=d\one,\qquad d+B_{44}=1/3 .
\]
Indeed the last equation recovers $m=1/3+B_{44}$ and the upper
left block has sum $2d+B_{44}=1-m$.

Nonnegative matrices with all row and column sums equal form the
cone generated by permutation matrices. To see this, for positive
common sum the support satisfies Hall's condition by summing over
any set of rows and their neighboring columns. Hence there is
a supported permutation. Indeed, if a maximum matching missed a
row, alternating paths from it would reach only matched columns.
Each reached column leads to a distinct matched row, so the
reached rows would outnumber their neighbors. Subtract the
smallest entry on a supported permutation times its permutation
matrix and repeat, decreasing the support. Each permutation
matrix spans an extreme ray by its support. Thus the vertices of
the slice are precisely the permutation matrices rescaled by
$d+B_{44}=1/3$. If the permutation misses the corner, $m=1/3$
and $A$ has two entries $1/3$ in distinct rows and columns.
If it uses the corner, $m=1/2$ and $A$ has three entries $1/6$
on a permutation.

There are at most $10\cdot18/3=60$ candidates of the first kind.
For a fixed $C$ there are eighteen choices for the two positions,
and any of the three positive coordinates can serve as $C$,
since a common row or column would put all three positive
coordinates in one $H_M$, of mass one.
There are at most $10\cdot6=60$ of the second kind.
All candidates are vertices of $\mathcal P$. For a uniform triple,
each pair of its cuts occurs together in some $H_M$, as shown by
the swap description. That inequality is tight and fixes the sum
of their two weights at $2/3$. These sums and the zero coordinates
determine the point. In the second case the inequality $y_C\le1/2$
is valid throughout $\mathcal P$ by the slice description. Thus
any convex decomposition of this point stays in the region just
analyzed, where it is already a vertex.

\smallskip
\noindent\emph{Identification of the facets.}
All the stated $F_b$ are nonnegative on the generators, since
$T_M$ is half the sum of the three cuts isolating the individual
pairs of $M$. A triangle slack is two on precisely the three
cuts keeping its two positive labels together opposite the
negative label, and zero elsewhere. The support identifies the
unique pair always together and the unique label always opposite
that pair. These give sixty distinct normalized uniform triples.
For any of their three choices of $C$, feasibility places the
other two entries in distinct rows and columns.
A pentagonal slack is six at the cut separating the positives
from the rest, two at the three cuts swapping one positive label
with the zero label, and zero elsewhere. The three swaps identify
the zero label by their common endpoint and the positives by the
other endpoints. These give sixty distinct points of the second
kind, since feasibility forces the three smaller entries into
distinct rows and columns. This exhausts the vertices.
\end{proof}

In particular, $\cone(\mathcal G)$ is exactly the cone generated
by the tripods tight at $u$. Each such tripod has equal row sums
by first variation and is a sum of cuts, hence satisfies both
families of inequalities. We now derive the pentagonal inequalities
from Ptolemy and equal row sums, allowing small errors in Ptolemy.

\begin{lemma}\label{lem:pent}
Let $M$ be a pseudometric on six labels with common row sum $r>0$.
If $M$ satisfies~\eqref{eq:pt}, every pentagonal slack is nonnegative,
and equality requires a coincident pair of opposite signs in $b$.
For the quantitative assertion keep the pseudometric and common
row sum hypotheses, assume all off-diagonal entries are at least
$2t>0$, and suppose~\eqref{eq:pt} holds with an additive error $\eta\ge0$ on the
right. If $t^2>3\eta$, every pentagonal slack is at least
$2(t^2-3\eta)/r$.
\end{lemma}

\begin{proof}
Let $P$ be the positive triple, $i,j$ the negatives and $k$ the
unused label. Write
\[
 L=M_{ij},\qquad a=M_{ik},\qquad b'=M_{jk},\qquad A=L+a+b'.
\]
The sum of the three distances in $P$ also equals $A$, by summing
rows in each triple and canceling cross terms. Thus
\[
 F_b(M)=2r-2L-2A=2\delta,\qquad \delta=r-A-L.
\]
Thus $F_b\ge0$ says precisely $2L+a+b'\le r$, the second facet
type in~\cite[Appendix~C]{Wang}. For fixed $P$ this slack is smallest when $L$ is the largest edge
in its triple. A lower bound for this choice therefore applies
to all three choices of the unused label. If $L=0$, the slack is $2r$,
so assume $L>0$.

Put $(u_l,v_l,w_l)=(M_{il},M_{jl},M_{kl})$ for $l\in P$.
We have $\sum u_l=L+b'+\delta$ and $\sum v_l=L+a+\delta$.
For $P\setminus\{l\}=\{n,o\}$ the row at $l$ gives
\[
 M_{no}=A-r+u_l+v_l+w_l=u_l+v_l+w_l-L-\delta .
\]
Since $v_l+w_l\ge b'$ and $M_{no}\le u_n+u_o$, we obtain
$u_l\le L+\delta$. Similarly $v_l\le L+\delta$.

Let $g=\max(\delta,0)$ and $C=L+g$. Increase the two vectors
coordinatewise, if necessary, to sums $C+b'$ and $C+a$ with all
entries at most $C$. There is room since $a,b'\le C$. This only
increases the off-diagonal sum $\sum_{l\ne n}u_l v_n$ in the weak
sense. For $\delta<0$ we can make the increase strict, since the
original coordinates are all less than $C$ and we can add positive
amounts to different indices of the two vectors.

At the new sums the dot product is at least $ab'$. Indeed a bilinear
minimum on the product of the two box sections is attained at a
pair of vertices by minimizing in succession. Each vertex fixes at
least two coordinates at endpoints. The vertices are permutations
of $(C,b',0)$ and $(C,a,0)$, and opposite ordering minimizes their
dot product. It follows that the original vectors satisfy
\begin{equation}\label{eq:box}
 LA-3\eta\ \le\ \sum_{l\ne n}u_l v_n\ \le\
 (C+b')(C+a)-ab'=C(C+a+b').
\end{equation}
The lower bound sums Ptolemy over the three unordered pairs in $P$
with $i,j$ fixed. When $\eta=0$, a negative $\delta$ would make
the upper bound strict with $C=L$, which is impossible.

For the quantitative estimate subtract $t$ from each entry of the
enlarged vectors. The new cap is $C-t$ and the two sums are
$(C-t)+(b'-2t)$ and $(C-t)+(a-2t)$. The same vertex argument gives
a dot product at least $(a-2t)(b'-2t)$. Restoring $t$ gives at least
\[
               ab'+t(2C-a-b')+t^2\ge ab'+t^2 .
\]
Consequently $g(2L+a+b'+g)\ge t^2-3\eta$. When the right side
is positive, $g=\delta>0$ and the second factor is $r$.

Finally suppose $\eta=0$ and $F_b(M)=0$. Then $L$ must be largest,
since otherwise some slack would be negative. Here $\delta=0$,
so equality in~\eqref{eq:box} requires $\sum_l u_l v_l=ab'$.
If all $u_l,v_l$ are positive, this is impossible for $ab'=0$.
For $ab'>0$ apply the improved dot product bound with $2t$ smaller
than $a,b'$ and every $u_l,v_l$. Only these lower bounds enter the
dot product argument. Thus a positive and a negative label coincide.
\end{proof}

By~\eqref{eq:tri} and Lemmas~\ref{lem:facets} and~\ref{lem:pent},
a nonzero Ptolemaic table with equal row sums belongs to
$\cone(\mathcal G)$. The zero table is immediate. This proves the
uniform assertion of Theorem~\ref{thm:main}, since $2u^\tr Du=r/3$.

\section{An explicit radius for positive distances}
\begin{lemma}\label{lem:move}
Let $\epsilon=\|p-u\|_1\le10^{-5}$. For each $G\in\mathcal G$ there
exists a tripod $G(p)$ with constant potential at $p$ and
\[
                 \max_{i,j}|G(p)_{ij}-G_{ij}|\le8\epsilon .
\]
Given any disjoint pairs of labels left together by $G$, the
construction may keep all of those pairs together.
\end{lemma}
\begin{proof}
Since $p-u$ has sum zero, $|p(B)-u(B)|\le\epsilon/2$ for any block.
For a matching take arms $1/(6z_B)$. Here $|z_B-1/3|\le\epsilon$,
so each arm changes by at most $3\epsilon/(2-6\epsilon)$.
Retain any cut still balanced at $p$. For any other cut keep the
lighter triple $A$ as one block and divide the heavier triple into
a singleton and a pair. One may preserve any specified intact pair
there, as the triple contains at most one of the disjoint pairs.
Use arm one on $A$ and arms $z_A/z_B$ on the other blocks $B$.
We have $0<z_A\le\epsilon$ and $z_B\ge1/3-\epsilon$, so the two
new arms sum to less than $8\epsilon$. All choices give constant
potential by the arm formula.
\end{proof}

\begin{proof}[Proof of the explicit estimate in Theorem~\ref{thm:main}]
Set $\epsilon=\|p-u\|_1\le10^{-5}m^2$. Let $r_i$ be the row sums
of $D$ and $r$ their mean. Since $Dp=c\one$ and $D_{ij}\le1$,
\[
              |r_i-6c|\le6\epsilon,\qquad |r_i-r|\le12\epsilon .
\]
Make a hollow symmetric matrix $D'$ by adding
$(r-r_i)/4+(r-r_j)/4$ to each off-diagonal entry $D_{ij}$.
The row sums become $r\le5$ and each change is at most
$6\epsilon$, leaving distances at least $m/2$ off the diagonal.
By~\eqref{eq:tri}, $c\le1$ and $p_k\ge 1/6-\epsilon$, each triangle
slack on three labels in $D'$ is at least
\[
                (1/3-2\epsilon)m^2-18\epsilon>m^2/4 .
\]
Each product in~\eqref{eq:pt} changes by at most
$12\epsilon+36\epsilon^2$. Thus Lemma~\ref{lem:pent} applies with
$\eta=40\epsilon$ and $t=m/4$. Every pentagonal slack exceeds
$m^2/60$, since
\[
                      2(m^2/16-120\epsilon)/5>m^2/60 .
\]

Use the ten coordinates away from label six. The closed coordinate
box of radius $24\epsilon$ about $D'$ lies in $\cone(\mathcal G)$,
with the omitted entries reconstructed for the uniform law.
Indeed, each omitted entry has ten coefficients of absolute value
$1/2$ by~\eqref{eq:coords}. Hence the change in any facet slack is
at most $50\cdot24\epsilon<m^2/60$, proving the claim by
Lemma~\ref{lem:facets}. In any conical representation of any point
of the box the total weight is less than two. Each generator
contributes at least six to the sum of the ten coordinates, while
the sum for the point is at most $10(1+30\epsilon)<12$.

If the ten coordinates of $D$ were outside the cone generated by
those of the $G(p)$, a separating linear form $f$ would be positive
at $D$ and nonpositive on the latter cone. Normalize its coefficient
one-norm to one. At a maximizing corner $Y$ of the box,
\[
              f(Y)=f(D')+24\epsilon\ge f(D)+18\epsilon .
\]
Replacing each generator in a representation of $Y$ by its
perturbation loses at most $16\epsilon$ by Lemma~\ref{lem:move}.
The resulting value is positive, a contradiction. Finally the
representation on the ten coordinates gives equality everywhere
by~\eqref{eq:coords}, since both sides have constant potential at $p$.
\end{proof}

\section{Two separated clusters}\label{sec:clusters}
This section works on a finite set of arbitrary size. Suppose
$V=A\sqcup B$ with $|A|,|B|\ge2$. We describe a condition on
each internal pseudometric. For $A$ let
\[
                       D|_A=\sum_S x_S X_S,\qquad x_S>0,
\]
with cuts here taken on $A$ and one orientation chosen for each
nontrivial split used. For functions $f$ on $A$ constant on
coincident labels let $\Lip_A(f)$ be the least $L\ge0$ satisfying
$|f_i-f_h|\le L D_{ih}$ for $i,h\in A$. Assume that there are
linear functionals $\ell_S$ on these functions, vanishing on
constants, such that
\begin{equation}\label{eq:lip}
 f-\sum_S\ell_S(f)\one_S\ \text{is constant},\qquad
 |\ell_S(f)|\le K_A x_S\Lip_A(f).
\end{equation}
Use $T,y_T,\ell_T,K_B$ for the corresponding data on $B$.
Take $K_A,K_B\ge1$ and allow an empty list on a collapsed cluster.

\begin{proposition}\label{prop:clusters}
Let $D$ be a Ptolemaic pseudometric with $Dp=c\one$ for a probability
vector having $p_i\ge\mu>0$. Suppose the least distance between
$A$ and $B$ is one. Under the two internal cut representations
and~\eqref{eq:lip} on both sides, if the larger internal diameter
$\Delta$ satisfies
\[
                        \Delta\le\frac{\mu^5}{K_AK_B},
\]
then $D$ is a sum of tripods tight at $p$.
\end{proposition}

\begin{proof}
Exchange the clusters if necessary so that $P=p(A)\ge Q=p(B)$.
For any table $M$ let $E_A(M)=\sum_{i,h\in A}p_ip_hM_{ih}$ and
define $E_B(M)$ analogously. Abbreviate $E_A(D),E_B(D)$ to
$E_A,E_B$. The individual cut contributions are
\[
 U_S=2p(S)p(A\setminus S)x_S,\qquad V_T=2p(T)p(B\setminus T)y_T ,
 \qquad E_A=\sum_S U_S,\quad E_B=\sum_T V_T .
\]
For any $M$ satisfying $Mp=c_M\one$, subtract the weighted row
sums in the two clusters. The cross terms cancel, giving
\begin{equation}\label{eq:energy}
                 E_A(M)-E_B(M)=(P-Q)c_M .
\end{equation}
Since $c\ge P\ge1/2$ by a row in $B$ and both internal energies
are at most $\Delta$ by summing with weights $p_i p_j$, we have
$0\le P-Q\le 2\Delta$. Every nonempty proper subset $R$ of
either cluster has $p(R)\le P-\mu$, whence
$z_R\ge2\mu-2\Delta\ge\mu$ since $\Delta\le\mu^5\le\mu/2$.

\smallskip\noindent\emph{Mixed differences.}
For $i,h\in A$ and $j,k\in B$, Ptolemy and triangles give
\begin{equation}\label{eq:mixed}
 |D_{ij}-D_{ik}-D_{hj}+D_{hk}|
                   \le\frac{2D_{ih}D_{jk}}{D_{hk}} .
\end{equation}
Indeed the expression inside the absolute value multiplied by
$D_{hk}$ equals
\[
 D_{ij}D_{hk}-D_{ik}D_{hj}+(D_{ik}-D_{hk})(D_{hj}-D_{hk}).
\]
Two applications of Ptolemy bound the first two terms
together in absolute value by $D_{ih}D_{jk}$, and the final product
obeys the same bound by triangles.

We work modulo matrices on $A\times B$ of the form $r_i+s_j$,
which have zero mixed differences. Apply~\eqref{eq:lip} to each
row and then to the function $i\mapsto\ell_T(D_{i,\cdot}|_B)$.
The cross entries are, modulo these matrices,
\begin{equation}\label{eq:gamma}
             \sum_{S,T}\gamma_{ST}\one_S\one_T^\tr,\qquad
             |\gamma_{ST}|\le 2K_AK_B x_S y_T .
\end{equation}
For the bound, the difference of rows $i,h$ on $B$ has Lipschitz
constant at most $2D_{ih}$ by~\eqref{eq:mixed} and $D_{hk}\ge1$.
Thus the displayed function of $i$ has Lipschitz
constant at most $2K_B y_T$. In both applications the functions
are constant on coincident labels by these bounds and triangles. Applying $\ell_S$ proves~\eqref{eq:gamma}.

\smallskip\noindent\emph{Two choices for each pair of cuts.}
For each $S,T$ write $\bar S=A\setminus S$, $\bar T=B\setminus T$.
Start with either of the two splits
\[
 \begin{array}{c@{\qquad}c|c}
 + & S\cup\bar T &\bar S\cup T\\
 - & S\cup T &\bar S\cup\bar T .
 \end{array}
\]
If balanced use the cut. Otherwise retain the lighter side $L$
as one block and separate the heavier side into its two pieces
$R$ lying in the two clusters. Give $L$ arm one and each $R$ arm
$z_L/z_R$. Denote the resulting tight tripods by $G^+,G^-$,
suppressing $S,T$. They have diameter at most $2/\mu$ and
restrict on each cluster to the indicated cut multiplied by a
number between one and $2/\mu$.

On the cross rectangle each table is constant on the four
subrectangles of the two splits. Its coefficient of
$\one_S\one_T^\tr$ modulo row and column terms equals the value
on $S\times T$ plus that on $\bar S\times\bar T$ minus the other
two values. For the positive choice the entries with plus signs
are $1+a$ and $1+b$, while the other entries are $0$ and $a+b$,
with $a,b$ the two arms off $L$. The negative choice reverses the
roles. The same computation with $a=b=0$ covers balanced cuts.
Thus the coefficients are exactly $+2$ and $-2$.

Let $c^\pm$ be the two potentials and $b^\pm=E_B(G^\pm)$.
Since $2p(T)p(\bar T)\le 1/2$, we have
\begin{equation}\label{eq:cost}
 c^\pm\le 2/\mu,\qquad
 2\mu^2\le b^\pm\le 1/\mu,\qquad c^\pm/b^\pm\le 1/\mu^3 .
\end{equation}

\smallskip\noindent\emph{Allocation and completion.}
Suppose first that both cut lists are nonempty, so
$E_A\ge E_B>0$. Our ordering $P\ge Q$ allows us to match $B$
exactly first and complete the larger cluster $A$ afterwards.
Allocate $B$ energy $F_{ST}=U_S V_T/E_A$ to the pair $S,T$.
Taking nonnegative multiples $\lambda_+G^++\lambda_-G^-$ subject to
$\lambda_+ b^+ +\lambda_- b^-=F_{ST}$ realizes all coefficients
in the interval $[-2F_{ST}/b^-,2F_{ST}/b^+]$. This contains
$\gamma_{ST}$, since
\[
 F_{ST}\ge4\mu^4 x_S y_T/\Delta,\qquad
             2\mu F_{ST}\ge 2K_AK_B x_S y_T .
\]
Choose these multiples for every pair and call their sum $M'$,
with potential $c'$. Since $\sum_S F_{ST}=V_T$, the internal
distances in $B$ are exactly correct. By~\eqref{eq:cost},
$c'\le E_B/\mu^3\le\Delta/\mu^3\le\mu^2\le c$.
For each fixed $S$, the $A$ energy used on its cut is at most
\[
 \sum_T F_{ST}\left(1+\frac{P-Q}{\mu^3}\right)
      =\frac{U_S E_B}{E_A}\left(1+\frac{P-Q}{\mu^3}\right)
      \le U_S .
\]
The first bound follows from~\eqref{eq:energy} and~\eqref{eq:cost}
on the selected multiples, and the last from $E_B/\mu^3\le c$
and $E_A=E_B+(P-Q)c$. For $P=Q$ both bounds are equalities.
If either list is empty, $E_A\ge E_B$ gives $E_B=0$. Take $M'=0$
and $c'=0$. All the same conclusions hold, including equality
on every $A$ cut when $P=Q$, and~\eqref{eq:gamma} is an empty sum.

If $P>Q$, supply each missing multiple of $X_S$ on $A$ with a
tripod on the three blocks $S,\bar S,B$. All three have positive
$z$ since $Q<1/2$. Use reciprocal arms $1/z$ and scale to give
the desired internal distance. These tripods vanish inside $B$ and
have cross entries depending only on the row. The resulting table
has potential $c$ by~\eqref{eq:energy}, since both internal tables
are correct and $P-Q>0$. If $P=Q$, both internal tables already
agree, and adding $2(c-c')X_A$ gives potential $c$.

The remaining cross error has the form $r_i+s_j$ and has zero
weighted sums in every row and column. The row equations force
all $r_i$ equal, and then the column equations force every entry
to vanish. This proves the proposition.
\end{proof}

\begin{corollary}\label{cor:triple}
For two triples, the mass and distance hypotheses of
Proposition~\ref{prop:clusters} with $\Delta\le\mu^5/4$ suffice
without further assumptions on the internal tables.
\end{corollary}
\begin{proof}
In a triple let $a_i$ be the three nonnegative arms and choose
$i_0$ with smallest arm. Use the singleton cuts with $x_{\{i\}}=a_i$
and functionals $f_i-f_{i_0}$. Each difference has absolute value
at most $(a_i+a_{i_0})\Lip_A(f)\le 2a_i\Lip_A(f)$. A zero arm
therefore has zero functional and can be dropped. The expansion
holds with constant term $f_{i_0}$, including the fully collapsed
case. This gives $K_A=K_B=2$.
\end{proof}

\section{An absolute neighborhood}\label{sec:absolute}
We use a basic continuity observation. Suppose a finite list of
vectors in $\R^d$ varies along a sequence and converges entrywise.
If $x_n\to x$ and $x$ is interior to the cone of the limiting
list, then $x_n$ belongs to the corresponding cone eventually.
Indeed, otherwise separate along a subsequence by unit linear forms
positive at $x_n$ and nonpositive on the respective cones. A limit
of these forms is nonzero and nonpositive on a whole neighborhood
of $x$ while nonnegative at $x$, an impossibility. The same assertion
holds for convex hulls. In that case compare the value at $x_n$
with the maximum on the list and pass to the limit.

\begin{proof}[Proof of the absolute assertion of Theorem~\ref{thm:main}]
Suppose that there are failures with laws $p\to u$. We suppress
sequence indices. Rescale the tables to diameter one and pass to
a subsequence with $D\to D^0$. By~\eqref{eq:tri} all are
pseudometrics, and the limit satisfies Ptolemy and has equal
row sums. If there are no coincidences in $D^0$, the explicit
estimate applies eventually. Thus some labels coincide in the limit.

Let $\mathcal J$ be the partition into coincidence classes of $D^0$.
On its quotient the limiting law gives class $J$ mass $|J|/6$,
and the potential is a positive constant. By the first identity
in~\eqref{eq:coords}, which also holds at mass $1/2$ or more, no
class can have mass greater than $1/2$. Equality forces all labels
in the complement to coincide. In this case there are two triples.
Their internal diameters tend to zero while the least cross distance
tends to one. Rescale by the latter distance and apply
Corollary~\ref{cor:triple} with $\mu=1/7$ eventually.

It remains to consider one, two or three classes of size two,
called \emph{pairs} below, with all other classes singletons.
We first establish that any small perturbation of the limiting
quotient at the corresponding masses can be handled. We then
reduce the original sequence to such perturbations.

\smallskip\noindent\emph{Interior on the quotient.}
Consider the space of real symmetric hollow six-site matrices
constant on each $J\times K$ for $J,K\in\mathcal J$, with equal
row sums. Every facet form in Lemma~\ref{lem:facets} that vanishes
on $D^0$ vanishes identically on this space. For a tight triangle,
\eqref{eq:tri} forces its middle point to coincide with an endpoint,
so the form cancels. In a tight pentagon Lemma~\ref{lem:pent}
supplies two coincident labels of opposite signs. Their terms
cancel on the entire space, reducing the form to a tight triangle.
This proves the assertion.

It follows that a whole neighborhood of $D^0$ in this space lies
in $\cone(\mathcal G)$. Only generators that keep every pair
together can have positive coefficients there, since all entries
inside each pair vanish and the generators are nonnegative.
Thus on the quotient $D^0$ is interior to the cone of these
generators in the space of matrices of constant potential at the
limiting class masses. On the quotient use coordinates away from
one fixed class as in~\eqref{eq:coords}. These are valid both at
the limit and along the sequence since each class has limiting
mass in $(0,1/2)$. The generators just used can be perturbed by
Lemma~\ref{lem:move} while preserving every pair. They descend to
tripods on the quotient with constant potential for the class
masses $p(J)$.

The continuity observation now implies the following statement.
Any sequence of real symmetric hollow matrices on the quotient
with constant potential at the masses $p(J)$ and converging to the
quotient of $D^0$ belongs eventually to the cone of these perturbed
tripods. Indeed this holds on the indicated coordinates, and the
remaining entries follow by~\eqref{eq:coords}. With $n$ classes
the coordinate dimension is $(n-1)(n-2)/2$. Even for three pairs
this gives a full one-dimensional cone, generated at the limit
by the matching that preserves all three pairs.

\smallskip\noindent\emph{Removing interactions between pairs.}
Order the two members of each pair $r=(a,b)$ and put $d_r=D_{ab}$.
For distinct pairs $r=(a,b)$ and $s=(i,j)$ consider
\[
                    B_{rs}(D)=D_{ai}+D_{bj}-D_{aj}-D_{bi}.
\]
By~\eqref{eq:mixed}, $|B_{rs}(D)|=O(d_rd_s)$, since distances
between distinct classes stay bounded below. The matching tables
with edges $ai,bj$ or $aj,bi$ and the remaining two labels paired
give values $-2$ and $2$ respectively. Perturb both tables by
Lemma~\ref{lem:move}. Their values still have opposite signs and
absolute value at least one eventually. Both preserve every third
pair, so all other mixed differences vanish on them. Thus the
corrections commute.

Subtract a nonnegative multiple of the perturbed table of the
required sign to cancel $B_{rs}$, using zero when it already
vanishes. The coefficient is $O(d_rd_s)$. Do this for each pair
of pairs and let $N$ denote the residual matrix. It has constant
potential at $p$ and tends to $D^0$. For a fixed pair $r$,
only subtractions involving $r$ affect its internal entry and
the differences of its two rows. Their total coefficient is
$O(d_r\sum_{s\ne r}d_s)$. Thus when $d_r>0$,
\[
                       e_r=N_{ab}=d_r(1+o(1))>0
\]
eventually. When $d_r=0$ the two original rows agree by triangles
and the subtractions preserve this fact. We may pass to a
subsequence with a fixed set of pairs having $d_r>0$.

\smallskip\noindent\emph{Removing one pair at a time.}
Fix $r=(a,b)$ with $d_r>0$. Since the mixed differences vanish,
the following values are independent of the representative $i$.
\[
            v_J=\frac{N_{ai}-N_{bi}}{e_r}
                     \qquad(i\in J,\ J\ne r).
\]
Subtracting the potential equations for $a,b$ gives
\begin{equation}\label{eq:slope}
                   \sum_{J\ne r}p(J)v_J=p_a-p_b .
\end{equation}
There is a fixed $\kappa>0$ such that $|v_J|\le1-\kappa$
eventually. Indeed the two quantities
$d_r\pm(D_{ai}-D_{bi})$ are each at least a fixed positive
multiple of $d_r$ by~\eqref{eq:tri} with middle label $a$ or $b$.
Both masses stay bounded below, $c\le1$, and the distances to $i$
stay bounded below. Replacing the entries by those of $N$ changes
these quantities by $o(d_r)$, because the perturbed generators
are bounded and the total coefficient splitting $r$ is $o(d_r)$.

Consider generators from $\mathcal G$ splitting $r$ but preserving
all other pairs. They have distance one on $ab$. Their vectors of
row differences contain every vertex of the section
\begin{equation}\label{eq:section}
                   |v_J|\le1,\qquad \sum_{J\ne r}|J|v_J=0 .
\end{equation}
Indeed at a vertex all but at most one coordinate must be at box
endpoints, since otherwise two coordinates could be varied in
opposite weighted directions. This gives the following full list.
\begin{itemize}
\item With four singletons the vertices are the permutations of
$(1,1,-1,-1)$. Place two singletons with each of $a,b$ in a
balanced cut, putting those with positive signs with $b$.
\item With one further pair and two singletons, in that order,
the vertices are $\pm(1,-1,-1)$ and $\pm(0,1,-1)$. For the first
two use a balanced cut placing the further pair together with
$a$ or $b$. For the latter two match $a,b$ to the two singletons
in either order and leave the further pair intact.
\item With two further pairs the vertices are $\pm(1,-1)$.
Place one pair with each of $a,b$ in a balanced cut.
\end{itemize}
Perturb these generators at $p$ preserving all other pairs,
and divide by their respective distances on $ab$, which tend to
one. Their vectors of row differences satisfy~\eqref{eq:slope}
and converge to the indicated vertices. Omit one coordinate in
that affine equation, using a fixed class whose mass stays
positive. At the limit the projection is an affine isomorphism
on the hyperplane of the section. The listed vertices therefore
span the projected section by convex combinations, and the
origin has a neighborhood in that projection.
Every subsequential limit of $v$ is interior to the
projected section~\eqref{eq:section} by the margin $\kappa$.
The convex hull version of the continuity observation therefore
places $v$ in the convex hull of the perturbed vectors eventually.
Otherwise take a convergent subsequence of violating vectors and
apply the observation there. Equation~\eqref{eq:slope} restores
the omitted coordinate.

Subtract $e_r$ times the corresponding convex combination of the
normalized tripods. This eliminates the internal entry on $ab$
and makes rows $a,b$ equal. Each other pair is kept together, so
its internal entry, row differences and margin are unchanged. Repeat
for each pair. The total change tends to zero, since the normalized
tripods stay bounded and each $e_r$ tends to zero.

Neither nonnegativity nor Ptolemy is required of the residual
matrix in the continuity argument. It now descends to the quotient with constant
potential at the masses $p(J)$ and tends to the quotient of $D^0$.
By the interior argument it is eventually a sum of tight tripods
there. Pulling back to the six labels and restoring every subtracted
tripod gives the required exact decomposition, contradicting
failure. This proves existence of $\rho$ without a numerical bound.
\end{proof}

\section*{Research process}
Josh Winters directed this research. AI agents developed the
mathematical arguments, wrote and tested code, and prepared
the manuscript using OpenAI Codex. Claude Opus 5.6 reviewed the
proof notes and Claude Fable 5.2 independently reviewed a draft.
Exact rational calculations checked the facet list and eight
examples with coincident or nearly coincident labels. The proofs
do not depend on those checks. No human understanding or
verification of the mathematics is claimed.

\end{document}